\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\allowdisplaybreaks[2]
\title{Universal realization of discrete nodal-surplus laws}
\author{requirebuzz}
\date{}
\begin{document}\maketitle
\begin{abstract}
For independently signed real symmetric graph matrices, the centered, variance-normalized nodal surplus at the lowest eigenvalue can converge to any centered probability law with second moment at most one. The construction uses simple planar bipartite graphs of maximum degree three and diverging girth, strictly unit edge magnitudes, and a diagonal tending uniformly to zero. This disproves Alon--Berkolaiko--Goresky Conjecture 11.2. A different construction realizes the same laws at any selected eigenvalue index of cubic expanders, with unrestricted diagonal; a non-Gaussian limit is possible even with variance linear in the cycle rank.
\end{abstract}
\section{Statements}
Let \(h\) be real symmetric on a connected graph, with nonzero off-diagonal entries exactly on edges. Sign its edges independently and uniformly (the diagonal is fixed); let \(h'\) be the signed matrix. At the \(k\)-th eigenvalue, in increasing order, set
\[
 \sigma_k=\#\{uv\in E:h'_{uv}\psi_u\psi_v>0\}-(k-1),
 \qquad \beta=|E|-|V|+1.
\]
Genericity below means that for every signing and induced subgraph the spectrum is simple and eigenvectors are nonzero throughout their supporting connected component. All examples have this property. Alon, Berkolaiko and Goresky \cite[Conj.\ 11.2, (11.3)]{ABG} predict normal convergence in Kolmogorov distance, uniformly in \(k\), after centering and dividing by the standard deviation as \(\beta\to\infty\).
\begin{theorem}
For any random variable \(Y\) valued in \([0,1]\) there are simple planar bipartite 2-vertex-connected graphs of maximum degree three and girth tending to infinity, with generic signed matrices of unit edge magnitude and diagonal tending uniformly to zero, for which
\[
 \sigma_1/\beta\ \Longrightarrow\ 3/8+Y/8.
\]
All moments converge. With \(\operatorname{Var}(Y)>0\), the variance is asymptotic to \(\beta^2\operatorname{Var}(Y)/64\). Each finite example has its entire nodal-surplus law preserved under sufficiently small diagonal perturbations.
\end{theorem}
\begin{theorem}
Under all these graph and matrix restrictions, the possible weak limits of \((\sigma_1-E\sigma_1)/\sqrt{\operatorname{Var}\sigma_1}\) are exactly the centered laws with second moment at most one, even when \(\operatorname{Var}\sigma_1\to\infty\) is required. The same assertion holds at any prescribed index sequence on simple 3-regular expanders with unit edge magnitude, after dropping the diagonal bound, planarity and girth requirements.
\end{theorem}
\section{A finite signed design}
Fix \(d\ge1,N\ge2\). Begin with a directed acyclic cubic multigraph carrying a source \(o\) with value \(1\). A vertex takes the sum of its incoming values multiplied by positive edge weights and independent fair signs. Count an edge \(z\to v\) if \(s_{zv}u_zu_v<0\), where \(u\) denotes the resulting vertex values. From the source, send two parallel edges to the first of \(d\) mergers, using an intervening splitting vertex between successive mergers. The third source edge feeds a reference tree; the last merger feeds a signal tree. The two trees are ordered binary trees with \(N\) outputs. At each paired output, connect the signal by one edge and the reference by an additional splitter and two parallel edges to the same receiver. Each receiver has indegree three and outdegree zero. The trees and paired outputs embed in the plane in order, with the source-side connection in the outer face. Every edge lies on a cycle: for an edge on a path from the source to a receiver, use the path from the other tree to close it. Thus there are no bridges, and degree at most three implies there is no cut vertex. Counting vertices of indegree two and three gives \(\beta=d+2N\).

At merger \(j\) the weights are \(1,\tanh(2^{-j})\). Write \(\eta_j\) for the product of its two signs. Its contribution is exactly \(\mathbf 1_{\{\eta_j=-1\}}\). The absolute final signal is
\[
 U=\prod_{j=1}^d(1+\eta_j\tanh(2^{-j}))
  =\frac{\exp(\sum_{j=1}^d\eta_j2^{-j})}{\prod_{j=1}^d\cosh(2^{-j})},
\]
taking \(2^d\) distinct values with equal probabilities. Use weight \(2/\tau_i\) on signal receiver edge \(i\) and weight one on all other tree edges. Choose positive \(\tau_i\) unequal to all signal values. Conditional on upstream signs, receiver \(i\) sums three magnitudes \(1,1,2U/\tau_i\) with independent fair signs. If \(U<\tau_i\), the strict triangle inequalities make the minority sign count \(\operatorname{Bernoulli}(3/4)\); if \(U>\tau_i\), the third sign dominates, and the count is \(\operatorname{Binomial}(2,1/2)\). The receiver values never vanish. The receiver counts \(X_i\) are conditionally independent and their total with \(B=\sum_j\mathbf 1_{\{\eta_j=-1\}}\) has conditional mean \(B+3N/4+\#\{i:\tau_i<U\}/4\) and variance at most \(N/2\).

For the \(j\)-th ascending value of \(U\), prescribe the threshold count
\[
 \left\lfloor N F_Y^{-1}\bigl((j-1/2)2^{-d}\bigr)\right\rfloor .
\]
These counts are nondecreasing in \([0,N]\); place their successive differences as thresholds between the corresponding signal values, including the two outside intervals. For \(d\to\infty\), \(d=o(N)\), the rescaled count converges to \(Y\): the bounded monotone quantile is continuous off a null set, and midpoint grids converge. Conditional Chebyshev, \(0\le B\le d\), and \(\beta=d+2N\) yield the proposed limit for the finite design normalized by \(\beta\).
\section{Realization with unit edges and vanishing diagonal}
Fix a finite design and choose integer levels \(p_o=0,\ p_v>p_z\) on every oriented edge \(e:z\to v\), writing \(d_e=p_v-p_z\). Subdivide each edge into a path of length \(l_e=Ld_e\) with \(L\) even. All old vertices can have the same bipartite color. The graph is simple, planar, 2-vertex-connected and of maximum degree three; the cycle rank is unchanged and the girth is at least \(2L\). Choose \(\kappa>\tfrac12\log2\) close enough that
\[
 \Delta=2\cosh\kappa-3e^{-\kappa}\in(0,\rho/3),\quad
 \lambda_0=-2\cosh\kappa,\quad t=e^{-\kappa L}.
\]
Place entries \(-s\) with independent fair signs on the unit edges. Switching the interior vertices moves the path product \(s_e\) to the last edge. If \(w_e>0\) is the desired design weight, set
\[
 c_e=\log(2\sinh\kappa/(\Delta w_e)),\quad
 \kappa_e=\kappa+c_e/l_e,\quad
 V_e=\lambda_0+2\cosh\kappa_e .
\]
Use \(V_e\) on all interior vertices of that path. For \(\lambda\) near \(\lambda_0\), the interior path block of \(h'-\lambda I\) is positive definite because \(V_e-\lambda=2\cosh\alpha_e>2\). Solving the recursion with endpoint values \(f_z,s_e f_v\) gives at position \(j\) their linear combination with coefficients \(\sinh((l_e-j)\alpha_e)/\sinh(l_e\alpha_e)\) and \(\sinh(j\alpha_e)/\sinh(l_e\alpha_e)\). Consequently the Schur complement subtracts
\[
 r_e=\frac{\sinh((l_e-1)\alpha_e)}{\sinh(l_e\alpha_e)}
 \quad\text{from each endpoint diagonal and contributes}\quad
 -s_e q_e=-s_e\frac{\sinh\alpha_e}{\sinh(l_e\alpha_e)}
\]
off diagonal. Choose the source potential \(\lambda_0+\sum_{e\ni o}r_e(\lambda_0)\), all other old potentials zero. The source potential tends to \(-\Delta\), and the interior potentials to zero. At \(\lambda_0\), the old Schur complement has source entry zero, all other diagonals \(\Delta+o(1)\), and \(q_e=(\Delta w_e+o(1))t^{d_e}\). Its non-source block is bounded below by \(\Delta/2\) for large \(L\). The source coupling is \(O(t)\); completing the square leaves exactly one nonpositive eigenvalue, bounded below by \(-O(t^2)\). Indeed there is a nonzero source coupling (the neighbor in the reference tree is reached by a single edge). Since the Schur derivative is \(-I-C(B-\lambda I)^{-2}C^t\le-I\), the least eigenvalue \(\lambda_*\) is simple and equals \(\lambda_0+O(t^2)\). Its source value is nonzero and can be normalized to one. At \(\lambda_*\), \(Lt^2=o(1)\) implies the same relative off-diagonal asymptotics.

Writing \(f_v=t^{p_v}y_v\) gives, after dividing each row by \(t^{p_v}\), incoming coefficients \(\Delta w_e+o(1)\) with the prescribed signs and outgoing coefficients \(O(t^{2d_e})\). The limiting system away from the source is triangular with diagonal \(\Delta\), and therefore \(y_v\to u_v\). There are finitely many path sign products, so one large \(L\) works for all. Every old value is then nonzero with its prescribed sign.

To ensure genericity use an arbitrarily small diagonal perturbation. For any induced subgraph and signing, require a nonzero spectral discriminant and, in each connected component, nonzero resultants with each one-vertex-deletion polynomial. These polynomials are not identically zero even with all off-diagonal entries fixed. To see this, temporarily scale the edges by \(\epsilon\) and choose distinct diagonal values \(a_v\). The eigenvector starting at \(u\), normalized there to one, has at graph distance \(j\) a leading coefficient at order \(\epsilon^j\) equal to
\[
 \sum_{\substack{P:u\leadsto v\\ |P|=j}}
  \frac{\prod_{xy\in P} h'_{xy}}{\prod_{x\in V(P)\setminus\{u\}}(a_u-a_x)} .
\]
Induction in the eigenvector equation gives this expression. Shortest paths have different vertex sets unless identical, because distance from \(u\) determines the order; the expression is a nonzero polynomial in the variables \((a_u-a_x)^{-1}\). Choose the diagonal generically and use small \(\epsilon\), then divide the matrix by \(\epsilon\) to recover the original fixed edges. The squared eigenvector coordinates are proportional to the diagonal cofactors at simple roots, giving the nonzero resultants. Finitely many discriminants and resultants together define a dense open set.

After perturbation preserve the open conditions on endpoint signs, simplicity and the strict inequalities \(V-\lambda_*>2\) throughout paths. Interior values have no zeros by genericity. A positive interior maximum or negative interior minimum is incompatible with \(y_{j-1}+y_{j+1}=(V-\lambda_*)y_j\). Thus no interior sign run enclosed by the opposite sign is possible; a path contributes one precisely when the switched endpoints disagree, reproducing the finite design exactly. Pick \(\rho\downarrow0\) and then \(L\) sufficiently large for each finite design. This proves Theorem 1, including moment convergence by boundedness.
\section{A finite law and all standardized limits}
Take \(d=1\), with every threshold between the two output values. The small signal has \(B=1\), the large signal \(B=0\); hence the exact law is
\[
 \tfrac12\mathcal L(1+\operatorname{Bin}(N,3/4))
 +\tfrac12\mathcal L(\operatorname{Bin}(2N,1/2)).
\]
Its mean is \(7N/8+1/2\), and the variance is \(11N/32+(N/4-1)^2/4\sim\beta^2/256\). At \(N=2\), counting all \(4096\) original design signings gives counts \(128,640,1536,1664,128\) at \(0,1,2,3,4\), respectively. The standardized limit places equal mass at \(-1,1\). At continuity points approaching \(1\) from below the difference from the Gaussian cdf tends to \(\Phi(1)-1/2\), giving a positive lower bound for the limiting Kolmogorov distance and disproving the conjecture at \(k=1\).

For any weak limit, uniform second-moment bounds give uniform integrability of the first moments, and the second moment is lower semicontinuous. Conversely, let \(X\) be centered with variance at most one. Clip to \([-j,j]\) and recenter to obtain \(X_j\) of variance \(v_j\le1\), since clipping is a contraction and variance is half the expected square of the difference of independent copies. With probability \(1-1/j\) use \(X_j\); otherwise put equal mass at \(\pm\sqrt{j-(j-1)v_j}\). These bounded laws have variance one, mean zero, and converge weakly to \(X\). Affine rescaling moves each into \([0,1]\); apply Theorem 1 then standardize again. For each \(j\) choose a member large enough for bounded-Lipschitz distance at most \(1/j\), girth and variance at least \(j\), and diagonal norm at most \(1/j\). This gives the assertion including possible loss of variance in the weak limit.
\section{Cubic expanders and prescribed indices}
Write \(b=d+2N\) for the old cycle rank. There are \(v=2(b-1)\) cubic design vertices and \(M_0=3(b-1)\) edges. Introduce a midpoint \(z_e\) on each edge, attach a new vertex \(y_e\) by an edge, then join all \(y_e\) in a cycle. The new graph is simple and cubic with \(8(b-1)\) vertices and cycle rank \(\beta'=4b-3\). An order of the cycle yielding uniform edge expansion exists as follows. Contract each pair \(z_e,y_e\); the fixed part is the once-subdivided connected graph \(T\) of \(P=v+M_0\) vertices. For \(s\le P/2\), at most \(2(eP/(\alpha s))^{\alpha s}\) subsets of size \(s\) can have \(T\)-boundary at most \(\alpha s\), because the root bit and boundary on a spanning tree determine the subset. If the subset contains \(a\) midpoints, the same boundary bounds \(|3(s-a)-2a|\); for \(\alpha\le1/10\) this means \(0.58s\le a\le0.62s\). In a uniform cyclic order, occupied positions are a uniform \(a\)-subset of \(M_0\) positions. The probability of a cycle boundary at most \(\alpha s\) is bounded by
\[
 \frac{2(eM_0/(\alpha s))^{\alpha s}}{\binom{M_0}{a}}
 \le 2(eP/(\alpha s))^{\alpha s}\exp(-cs\log(P/s)).
\]
Here \(\binom{M_0}{a}\ge(M_0/a)^a\), \(M_0/P=0.6\), and \(P/s\ge2\). A sufficiently small absolute \(\alpha\) leaves an upper bound \(4\exp(-c's\log(P/s))\) after multiplying the two bounds; summing over \(s\le\sqrt P\) and separately over larger \(s\) gives \(o(1)\). Undoing contraction preserves positive expansion: if an original cut has size \(r\), at most \(r\) pairs are split. Moving their included endpoint out changes the boundary to at most \(4r\); the two contracted sides have size at least \((|A|-r)/2\) for the smaller original side \(A\).

For a prescribed \(k\) with \(k-1\le2M_0\), choose \(k-1\) vertices among the midpoints and cycle vertices to receive \(\delta=-1\); the others receive \(\delta=1\). Old potentials are zero at the source and one elsewhere, midpoint \(e\) has potential \(\delta_{z_e}/(w_et^{d_e})\), and cycle vertex \(y_e\) has potential \(\delta_{y_e}T\). Choose \(t\downarrow0\) first, \(T\) large afterward. With the cycle vertices absent, eliminate midpoints at \(|\lambda|\le1/4\). The old Schur complement is an \(O(t)\) perturbation of \(\operatorname{diag}(0,1,\ldots,1)-\lambda I\); the induced off-diagonal entry per old edge is \(-s_e w_et^{d_e}(1+O(t))\), with \(s_e=\delta_{z_e}s_{zz_e}s_{z_ev}\). Inertia at the two endpoints shows exactly one simple root in the interval; the number below it is the number of negative midpoint potentials. The same triangular scaling as before gives old vertex signs from the design. The midpoint value
\[
 f_{z_e}=\frac{s_{zz_e}f_z+s_{z_ev}f_v}{\delta_{z_e}/(w_et^{d_e})-\lambda}
\]
is dominated by the earlier endpoint in its numerator. The two half-path edges therefore contribute \(\mathbf1_{\{\delta_{z_e}<0\}}\) and the original edge count. Restore the cycle. The inverse high-potential block is \(\operatorname{diag}(\delta_y)/T+O(T^{-2})\), adds the appropriate negative inertia, preserves the earlier signs, and gives
\(f_{y_e}=\delta_{y_e}s_{z_ey_e}f_{z_e}/T+O(T^{-2})\) for fixed \(t\). Thus the near-zero eigenvalue is at index \(k\). All sign relations can hold simultaneously by finiteness. The attachment edges contribute the negative cycle-potential count; the two negative-potential counts cancel \(k-1\). The cycle signs are still independent fair after conditioning on the other signs and contribute an independent \(\operatorname{Binomial}(M_0,1/2)\). Diagonal perturbation gives genericity with the same law. For larger \(k\), negate the construction for index \(|V|+1-k\); the surplus law is reflected in \(\beta'\).

In particular the law at the direct indices is that of \(W=B+\sum_iX_i+\operatorname{Bin}(M_0,1/2)\); the reflected law is \(\beta'-W\). As \(d\to\infty,d=o(N)\) the direct normalized limit is \((15+Y)/32\), the reflected one \((17-Y)/32\), and the variance divided by \((\beta')^2\) tends to \(\operatorname{Var}(Y)/1024\). Substituting \(1-Y\) in reflected examples gives the same centered standardized limits. The previous diagonal argument proves classification at arbitrary specified indices.

For a nonnormal example with linear variance, use \(d=1\) with only \(\lfloor c\sqrt N\rfloor\) thresholds between the two signals, \(c>0\), and put all others above both signals. The two conditional means differ by \(c\sqrt N/4+O(1)\); both conditional variances of the receiver sum are \(3N/16+o(N)\). After adding the independent cycle count, the variance in either condition is \(27N/16+o(N)\). The conditional bounded summands satisfy the central limit theorem; centering and dividing by \(\sqrt N\) gives equal normal components of variance \(27/16\) and opposite means \(\pm c/8\). Its standardized version is non-Gaussian (its characteristic function has real zeros). This concerns support-graph expansion, not eigenvector delocalization under unbounded potentials.

\noindent AI tools used: ChatGPT
\end{document}